\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[english]{babel}
\usepackage[textwidth=157mm,textheight=238mm,top=29mm,
            headheight=14pt,headsep=15pt,footskip=27pt]{geometry}
\usepackage{amsmath,amsthm}

\usepackage{newpxtext,newpxmath}
\usepackage{microtype}
\usepackage{enumitem,booktabs,caption,fancyhdr}
\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\usepackage{titlesec}
\definecolor{ink}{HTML}{153F54}
\definecolor{sea}{HTML}{00695F}
\definecolor{rust}{HTML}{A33A27}
\definecolor{slate}{HTML}{485761}
\usepackage[unicode,colorlinks,linkcolor=ink,citecolor=ink,urlcolor=ink,
            pdfdisplaydoctitle=true,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Integer Min-Plus Convolution with Unbounded Integer Registers},
  pdfauthor={AI-generated research manuscript},
  pdfsubject={AI research candidate. Exact values, witnesses and tie counts in an augmented bit model.},
  pdfkeywords={MinConv, integer min-plus convolution, prescribed entries, unbounded integer registers, Lean}}
\ifdefined\pdfinfoomitdate \pdfinfoomitdate=1 \fi
\ifdefined\pdftrailerid \pdftrailerid{} \fi
\ifdefined\pdfsuppressptexinfo \pdfsuppressptexinfo=15 \fi
\input{glyphtounicode}
\renewcommand{\subsectionmark}[1]{}
\titleformat{\section}{\large\bfseries}{\thesection}{.75em}{}
\titleformat{\subsection}{\normalsize\bfseries}{\thesubsection}{.65em}{}
\titlespacing*{\section}{0pt}{12pt plus 2pt minus 2pt}{5pt}
\titlespacing*{\subsection}{0pt}{10pt plus 2pt minus 1pt}{3pt}
\setlist{leftmargin=1.75em,itemsep=3pt,topsep=4pt,parsep=0pt}
\newtheorem{lemma}{Lemma}
\newcommand{\step}[1]{\par\smallskip\noindent\textbf{#1.}\enspace}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\textsc{doi}:\nolinkurl{#1}}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newtheorem*{anchor}{Theorem A}
\newtheorem*{lift}{Theorem B}
\newcommand{\bits}{\operatorname{bits}}
\newcommand{\poly}{\operatorname{poly}}
\newcommand{\one}{\mathbf{1}}
\newcommand{\BB}{\mathcal B}
\newcommand{\F}{\mathbb F}
\newcommand{\oo}{\widetilde O}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries Integer Min-Plus Convolution\\[3pt]
with Unbounded Integer Registers\par}
\vspace{10pt}
{\large AI-generated research manuscript\par}
\vspace{3pt}
{\small AI research candidate \enspace$\cdot$\enspace Version 1
 \enspace$\cdot$\enspace 16 December 2026\par}
\end{center}
\begin{abstract}
We study integer min-plus convolution with unbounded integer registers.
Only exact addition, subtraction and comparison on these auxiliary
registers have unit cost. We charge ordinary operations by bit length.
For two signed binary arrays of total length \(L\), we compute every
minimum, an attaining pair and the exact number of attaining pairs in
deterministic worst-case time
\((L+1)^{3/2}\exp(O(\sqrt{\log(2+L)}))\poly(\BB)\),
where \(\BB\) covers input and address widths. One witness per local diagonal
suffices to refine the answer by a bit. We recover ties in a separate pass.
Lean checks the binary program and a finite charge bound. A separate
paper argument removes the exponential factor by lifting linear
transforms to integer addition circuits.
Neither bound applies here to arbitrary real inputs or establishes the
same time on a short-word Word RAM.
\end{abstract}

\section{Problem and results}
Let \(A,D\) be finite arrays of signed binary integers of lengths \(l,r\),
indexed from zero, and let \(L=l+r\). For each attainable index sum \(k\), define
\[
 I_k=\{i:0\le i<l,\ 0\le k-i<r\},\qquad
 m_k=\min_{i\in I_k}(A_i+D_{k-i}).
\]
Report, in increasing order of \(k\) with \(I_k\ne\varnothing\),
\[
 \left(m_k,\ i,\ k-i,\ \big|\{a\in I_k:A_a+D_{k-a}=m_k\}\big|\right),
 \qquad i\in I_k,\quad A_i+D_{k-i}=m_k .
\]
The index range is \(0\le k<L-1\) if both arrays are nonempty. Otherwise
the output is empty. Equal values at different indices remain distinct.

\begin{anchor}
In Model A of Section~\ref{model}, a uniform deterministic algorithm
returns these records in worst-case time
\[
 O\big((L+1)^{3/2}\exp(O(\sqrt{\log(2+L)}))\poly(\BB)\big).
\]
\end{anchor}
\begin{lift}[Paper strengthening]
In the same model the same output can be obtained deterministically
in \(O((L+1)^{3/2}\poly(\BB))\) worst-case time.
\end{lift}

Appendix~\ref{extra} changes only the method for computing prescribed
entries of a sparse product. Section~\ref{evidence} identifies the
formal statements and the remaining paper arguments.

\newpage
\section{Model and comparison}\label{model}
\subsection{What a step costs}
The ordinary machine has random access to binary data. Count input,
initialization, addresses, control, indexing, arithmetic and output by
bits. An operation on ordinary \(v\)-bit quantities, including multiplication
and Euclidean division, can be implemented in \(O((v+1)^2)\) bit steps.
Multiword quantities incur their full costs. We use sign and magnitude
and allow leading zeros. Write \(\ell(x)=\lfloor\log_2 x\rfloor\) for
positive \(x\), \(\ell(0)=0\), and \(\bits(x)=1+\ell(x)\).
With \(M\) the largest supplied magnitude length, increased to at least one,
take
\[
 \BB=M+\bits(L)+6 .
\]
This parameter covers sign and ordinary address widths up to fixed
factors. The storage used below is polynomial in \(L+M+2\), measured in
ordinary bits and register cells. Addresses need \(O(\log(2+L+M))\) bits.

Model A adds unbounded integer registers with the sole initial constant
one. Each exact addition, subtraction and comparison costs one, with
ordinary addressing still charged. Zero is obtained by subtraction and
copying by addition to zero. Every doubling costs an addition. There is
no register multiplication, division, floor, remainder, shift, bit access,
or conversion to a word or address. A comparison supplies one Boolean.
We use \(\widetilde O(\cdot)\) to suppress fixed powers of the logarithm
of the indicated size.

\subsection{Which guarantee is being compared?}
Cygan et al.~\cite[Section 1.2]{cmww} call the first \(n\) values for
two length-\(n\) arrays \emph{MinConv}, allowing polylogarithmic dependence
on the magnitude bound. Restricting our output gives their values.
Conversely, reversing both arrays supplies the other end for values.
This equivalence of value problems alone gives no tie counts.
Fischer, Jin and Xu~\cite[Section 1, footnote 1]{fjx} specify polynomial
weights and a \(\Theta(\log n)\)-bit Word RAM allowing randomness.
Alman and Vassilevska Williams~\cite[p.~10]{aw} report a refutation of
the usual hypothesis. Our model gives no such implication.

For arrays of length at most \(n\), including \(+\infty\), Chen, Mao and
Zhang~\cite[Lemma 5.1]{cmz} give all values and finite witnesses in
deterministic \(\oo(n^{1.99985})\poly(\BB)\) bit time via
\cite[Section 4]{cimy}. Zhou~\cite[Definition 3.4, Lemmas 3.5--3.6
and Appendix B]{zhou} gives exponent \(1.9601397040925\) with joint
error at most \(\eta\) and a polynomial factor in \(\BB+\log(1/\eta)\).

Liu~\cite[Theorem 1.1 and Appendix A]{liu} gives deterministic
\(O(n^{1.8340})\) time for equal-length real arrays, returning the least
minimizing first index. Real copying, addition and comparison have unit
cost. Differences use pairs. The stated polynomial bound on the number
of original summands per register implies \(O(M+\log n)\) bits on
integer inputs, hence a short-word simulation for polynomial magnitudes.
This is our reading of the invariant. That theorem does not specify tie
counts. Our packing has no such summand bound. Liu reduces
to sparse modular listing. The packed products in that proof use
a rational rectangular multiplication bound and a fixed-block
implementation \cite[Lemma 2.1]{liu}. We use neither dependency.
These comparisons concern stated guarantees and imply no priority claim.

\newpage
\section{Refining a diagonal}\label{refine}
\subsection{One side suffices for blocking}
Put \(m=\max(1,\max_z\bits(|z|))\) over all inputs, with \(m=1\) for
no entries, and \(T=2^m\). Compute
\[
 d=\lceil\bits(L)/2\rceil,\quad b=2^d,\quad N=b^2,\quad
 w=m+2d+5,\quad H=2^w .
\]
Thus \(L<N\le4(L+1)\), \(4N<H\), and \(w\le\BB\).
Use the following two functions, zero outside the specified intervals.
\[
 X(a)=4T-A_a\quad(0\le a<l),\qquad
 Y(q)=4T-D_{q-N}\quad(N\le q<N+r).
\]
Compute these in extended precision, including the sign. This negates both objectives and
adds a common shift to each. A valid pair scores strictly above \(6T\).
A pair with a padded entry scores below \(5T\). Each term is below \(H\).
For every valid \(k\) we may therefore maximize
\(X(a)+Y(k+N-a)\) over \(0\le a<N\). Subtracting the maximum from
\(8T\) recovers \(m_k\), with all maximizing indices preserved.

For \(0\le k<N\), \(0\le g<b\) maintain one state. Its candidates,
indexed by \(0\le i<b\), have coordinates and rewards
\[
 a_i=gb+i,\qquad j_i=k+N-a_i,\qquad U_i=X(a_i),\qquad V_i=Y(j_i).
\]
Here \(0\le j_i<2N\). We partition only the left indices. Every state
has exactly \(b\) candidates, including any padding, and
there are \(n=Nb\) states. We discard extraneous output diagonals at the
end. The algorithm never forms the \(nb\) candidate list.
Keeping only the left block avoids splitting a right interval when it
crosses a block boundary. The price is a displacement field with \(2b\)
possible values.

\subsection{A witness survives each refinement}
For \(s\ge0\) write \(z_s=\lfloor z/2^s\rfloor\). Put \(e_s(z)=z_{s-1}\bmod 2\)
for \(s>0\). Set \(e_0(z)=0\). These are operations on the ordinary input
representation. Let \(F_s(i)=(U_i)_s+(V_i)_s\). At \(s=w\) all scores
vanish, so we initialize every left offset \(p\) to zero.

\begin{lemma}\label{survive}
Suppose \(s>0\) and \(p\) maximizes \(F_s\). Among offsets tied with
\(p\), any one maximizing \(e_s(U_i)+e_s(V_i)\) maximizes \(F_{s-1}\)
over the entire state.
\end{lemma}
\begin{proof}
Put \(v=F_s(p)\). Offsets scoring less than \(v\) reach at most
\(2(v-1)+2=2v\). The anchor reaches at least \(2v\).
For old maximizers the new score is \(2v\) plus the two bits.
\end{proof}

An old loser can tie. For example, prefixes with sums \(1\) and \(0\)
can append bit pairs \(00\) and \(11\) and both finish at \(2\).
Hence a final count restricted to the surviving branch can be wrong.

\step{Example}
Take \(A=(0,1)\), \(D=(-1,0)\), \(k=1\).
With \(T=2\), the two valid pairs have rewards \((8,8)\) and
\((7,9)\). Removing one low bit from each term gives sums 8 and 7.
Refinement can therefore keep the first pair alone. At full precision
both sums are 16. The correct record with that witness is \((0,0,1,2)\).

\newpage
\section{Batched equality tests}\label{queries}
A prescribed product takes left records (row, key), right records (key,
column) and requests (row, column). For each request count matching
record pairs, retaining all multiplicities. This is the inner product of
the two vectors of key frequencies. No rectangular output is required.

\begin{lemma}\label{batch}
Fix \(0\le s\le w\) and \(0\le h\le d\). Given one request \((p,x,y,c)\) per state,
with \(p<b\), \(x,y\in\{0,1\}\) and \(0\le c<4H\), all counts
\begin{equation}\label{test}
 \#\{i<b:F_s(i)=F_s(p),\ e_s(U_i)=x,\ e_s(V_i)=y,\
                       \lfloor i/2^h\rfloor=c\}
\end{equation}
reduce to a prescribed product with \(n\) left records, \(4n\) right
records and \(n\) requests. Fields have \(O(w)\) bits. Building these
lists and reading out the answers costs \(O(n\poly(\BB))\).
\end{lemma}
\begin{proof}
Use ordinary positional encodings, with \(R=4H\). Encode a bit after
an index in radix two, and append a segment number in radix \(R\).
Write \([r,z]=rR+z\) when \(0\le z<R\).
For every \(a<N\) write \(a=gb+p\), with \(0\le p<b\).
For each \(i<b\) emit the left record
\[
 \left([2a+e_s(X(gb+i)),\lfloor i/2^h\rfloor],
        [i+b-p,H+X(gb+i)_s-X(a)_s]\right).
\]
For every \(q<2N\) and \(0\le u<2b\), put \(j=\max(0,q+b-u)\).
Emit the right record
\[
 \left([u,H+Y(q)_s-Y(j)_s],\ 2q+e_s(Y(j))\right).
\]
For state \((k,g)\), request the pair
\(\big([2a_p+x,c],2j_p+y\big)\).
All low fields fit. Equality of outer names forces \(a=a_p\), \(q=j_p\)
and the bit and segment tests. Equality of the displacement fields then
forces \(u=i+b-p\), so \(q+b-u=j_i\ge0\). The remaining equality is
\[
 (U_i)_s-(U_p)_s=(V_p)_s-(V_i)_s .
\]
This is the score test in~\eqref{test}. Conversely, each passing \(i\)
gives exactly these two records. Each record takes a fixed number of
ordinary operations, including reads from the two materialized arrays.
\end{proof}

\step{Finding the new anchor}
At scale \(s>0\), run four batches with \(h=d,c=0\), one per bit
pair. Select the first nonempty pair in the order \(11,10,01,00\).
Starting at segment zero, go from level \(h+1\) to \(h\) by testing
segment \(2c\) at the new level, retaining \(2c\) if positive and
\(2c+1\) otherwise. The parent contains a match, so the chosen child
does too. After \(d\) levels the segment number is the required offset.
By Lemma~\ref{survive} it is a valid anchor for scale \(s-1\).

\newpage
\section{Prescribed entries using addition}\label{prod}
We use only Lemma P of the public manuscript~\cite[Section 3,
equation (1)]{P}, with one bucket, unit weights and scale one.
Neither of its three-list algorithms is used. Here is the specialization,
including the mechanism behind the model restriction.

\begin{lemma}\label{packing}
Let \(S(q)=2^{1+\lfloor\sqrt{\ell(q)}\rfloor}\). Given \(m_0\) records
in total and \(q\) requests, with names and each list length at most
\(2^u\), the prescribed counts in request order take
\(O((1+m_0+q S(q)^5)(u+1)^4)\) time in Model A.
\end{lemma}
\begin{proof}
Number the occurrences in each row by the number \(s\) of later requests
in that row. Put \(\Delta\le s+1<2\Delta\) for a power of two
\(\Delta\), and \(v=s+1-\Delta\). In this band a row and a slot \(v\)
identify a request even with repetitions. There are at most
\(r_0=\lfloor q/\Delta\rfloor\) active rows, since each has at least
\(\Delta\) requests in the original list. Renumber them from zero.

Put \(R_0=S(r_0)=2^t\), \(h=1+\lfloor\ell(r_0)/t\rfloor\).
For a row index \(i\) with \(h\) base-\(R_0\) digits \(z_\nu\) take
\[
 \alpha_i=\sum_{\nu<h}z_\nu(2R_0)^\nu+
             (2R_0)^h\sum_{\nu<h} z_\nu^2,\qquad
 0\le\alpha_i<M_0=r_0 R_0^5 .
\]
Indeed \(h\le t\), \(2^h\le R_0\), \(R_0^h\le r_0R_0\) and
\(hR_0^2+1\le R_0^3\). The high field stores the squared norm,
so no search for a common sphere is needed. If
\(\alpha_i+\alpha_j=2\alpha_a\), the low fields have no carries.
Their vectors average to the third vector, and their squared norms
average to its squared norm. Strict convexity forces \(i=j=a\).

Set \(\beta=2^{5u+2}\), \(E=2M_0\Delta\).
From one, build all powers \(\beta^e\), \(0\le e<E\), by doubling.
For the band's requests and active left rows form
\[
 W_j=\sum_{(i',j,v)}\beta^{\alpha_{i'}\Delta+v},\qquad
 V_\sigma=\sum_{(\sigma,j)\ {\rm right}}W_j,\qquad
 U_e=\sum_{(i,\sigma)\ {\rm left}:\,\alpha_i\Delta=e}V_\sigma .
\]
Each subscript on the left restricts the sum on the right. In one pass
over decreasing \(e\), starting at zero, replace \(Z\) by \(\beta Z+U_e\).
A matching triple contributes at
\((\alpha_i+\alpha_{i'})\Delta+v\). Thus the slot
\(2\alpha_a\Delta+v_0\) for \((a,j_0,v_0)\) sees exactly its count,
by reduction of the index equality modulo \(\Delta\) and then the
midpoint property. More explicitly, the exponent is below
\(2M_0\Delta\), and equality
\[
 (\alpha_i+\alpha_{i'})\Delta+v=2\alpha_a\Delta+v_0
\]
gives \(v=v_0\), then \(i=i'=a\). The unique occurrence in this
row and slot fixes the column. Each matching record pair contributes
once for that occurrence, independently of copies in other slots.
This reasoning about exponents requires no remainder operation
on a packed register. The descending pass pays for every empty slot
as well, using \(E(5u+2)\) doublings in total.

\newpage
Each coefficient, including those never requested, is at most \(2^{3u}\).
Use the signed routine of~\cite{P}, adding \(\beta/2\) to every
coefficient. Build that bias sum and \(\beta^E\) by successive doublings
and additions. The biased register \(z\) lies in \([0,\beta^E)\).
Double \(z\), emit one and subtract \(\beta^E\) if the threshold is met,
and emit zero otherwise. The residual again lies in the same interval.
Dividing the invariant by the threshold \emph{in the proof} shows that
this emits the leading binary digit at every step. Group the bits
\(5u+2\) at a time in ordinary memory and undo the bias.

Use binary tries on \(O(u+1)\)-bit names, with missing values zero.
A reverse scan assigns slots. Each band uses scans and trie accesses
for the records, requests, row codes and \(E\) positions. The ladders,
the descending pass and decoding cost \(O((E+1)(u+1))\) steps.
Since \(E\le2qS(q)^5\) and there are at most \(u+1\) bands,
including final lookup gives \(O((1+m_0+qS(q)^5)(u+1)^2)\)
pointer and register steps. The empty request list needs no bands.
For instance, the threshold \(\beta^E\) itself needs \((5u+2)E+1\) bits.
Materializing every power in binary would already cost
\(\Omega((u+1)E^2)\) bit writes for \(E\ge2\).
All scalar register inputs and operations preserve integrality.
An \(O((u+1)^2)\) charge per step covers ordinary words and addresses.
\end{proof}

\section{Recounting and total cost}\label{cost}
\begin{proof}[Proof of Theorem A]
Run the \(w\) refinements. At full precision run Lemma~\ref{batch}
once more with \(s=0,h=d,x=y=c=0\). It counts every offset matching
the final anchor score, irrespective of earlier choices.
For each valid \(k\), scan the \(b\) blocks for a winning block \(g\).
Output \(8T-F_0(p)\) and the original indices
\((gb+p,k-gb-p)\) from its anchor. Sum the recounted multiplicities
over exactly the blocks with that winning score. The blocks partition
the left indices, and the index sum fixes the right index. Section~\ref{refine}
excludes all padded pairs at this score. This proves all four fields.

Use \(u=3(w+2)\) in Lemma~\ref{packing}. Every field and length in
Lemma~\ref{batch} is at most \(R^3=2^u\), since \(R=4H>4N\).
In particular, \(u\) can depend on input precision without enlarging
the argument of \(S\). Long difference fields are ordinary bit strings,
used as trie paths. The number of product calls is exactly \(w(4+d)+1\).
Counting ties adds only one call. We have
\[
  n^2=N^3\le64(L+1)^3,\qquad
  S(4n)^5=\exp(O(\sqrt{\log(2+L)})).
\]
The controller initializes the \(n\) anchors directly. It can tabulate
all ordinary powers \(2^s\) for \(0\le s\le w\) by successive doublings
in \(O((w+1)^2)\) bit steps. Even recomputing a required power as a
binary string of zeros and a single one takes \(O(w+1)\) bit writes.
Each of the four output fields fits a sign if needed and \(w\)
magnitude bits, since the minimum has magnitude below \(2T\)
and the other fields are at most \(L\).

All remaining scans, input and output conversions, request generation,
array accesses and branches use \(O((1+n)(1+w(4+d))\poly(\BB))\)
bit steps. Lemma~\ref{packing} gives the claimed total.
\end{proof}

\newpage
\section{The program and its charges}\label{evidence}
For Theorem A, see \texttt{MinPlus.Wire.verified}
in \path{formal/MinPlus/Machine.lean}. Its arguments are arbitrary
lists of sign bits paired with finite lists of magnitude bits, least
significant first. Empty magnitudes and signed zeros are allowed.
The conclusion simultaneously decodes the output of \texttt{machine}
and bounds the charge of that execution. The predicate
\texttt{Signed.Solved} specifies the output length and every position,
including equality of the tie field with the length of the filtered list
of original left indices. The implementation never enumerates this filter.

\subsection{Finite account}
The controller copies the decoded arrays once, caches the scale and
addresses the anchor and answer arrays by \(kb+g\).
\texttt{Frame.raw} proves Lemma~\ref{batch} for the concrete lists.
\texttt{Frame.legal} establishes the field and length bounds.
\texttt{IntegerAP.certified} runs the fixed pointer program for the
product in an initially empty heap. The integer interpreter maps wide
cells into the real semantics by the standard integer embedding. Loading
one, adding, subtracting and comparing commute with this embedding.
The simulation preserves pointers, branches and the step counter.
\texttt{IntegerAP.read\_ok} adds \(4q+1\) ticks to read singleton buckets.

For a finite upper bound put \(z=\BB,\ u'=3(z+2),\ W=10u'+30\), and
\[
 G=10^4nW^2,\qquad C=10^{11}n S(4n)^5(u'+1)^4+8G .
\]
In \texttt{Wire.limit} the total is bounded by
\[
 z\big(4C+13G+z(C+3G)\big)+C+17G+10^4(L+1)z^2 .
\]
The actual header is \(u=3(w+2)\le u'\).
Each pointer tick pays the square of the corresponding word allowance.
In a batch the left, right, request and result passes cost at most
\(7G\). \texttt{Frame.loop\_ok} adds the four initial queries, the
\(d\) descent queries and the scans for choosing bits and children.
\texttt{Signed.outputs\_ok} justifies the final merge.
\texttt{Wire.volume\_sq} proves the bound on \(n^2\) above.

\subsection{Interpreting the charge}
The controller charges fixed array passes, including loop control,
and a bit conversion allowance. Here is the implementation argument.
In each record visit use a constant number of reads, writes, arithmetic
operations and tests on \(O(w+1)\)-bit fields. Use binary division and
schoolbook arithmetic. Materialize each list by a forward scan, sharing
the arrays and visiting each displacement once per right anchor.
Winner selection and summation each visit \(b\) blocks per valid output.
Reading and writing one signed magnitude costs \(O(z^2)\) even with
successive ordinary doublings. Use a separate work area starting at address zero after
normalizing leading zeros. Its offsets fit \(O(w+1)\) bits, even when
raw input addresses require more. Charge raw access to the conversion
allowance. Interpret heap lookup and update as indexed RAM operations. Fixed pointer instructions have bounded arity and use a stack
for scans. Thus Model A time is at most a constant times the displayed
charge. This last simulation and the asymptotic conversion are paper
arguments. Lean does not verify a bit interpreter or a native compiler.

\newpage
\appendix
\section{A paper strengthening by integer lifts}\label{extra}
\markright{Integer lifts}
This appendix proves Theorem B independently of the packing bound
in Lemma~\ref{packing}. It reuses the request bands and the reduction.
It is a paper proof only. We need only unit weights and a single
bucket. Compress the three sets of names by sorting, preserving equality.
For \(m_0\) records and \(q\) requests write \(J=2+m_0+q\).
After compression all names fit in \(O(\log J)\) bits. Here
\(\widetilde O\) suppresses fixed powers of \(\log J\).

\subsection{A shallow transform over an odd prime field}
Let \(p\) be an odd prime of \(O(\log J)\) bits, \(s=p-1\) and
\(\gamma\) a generator of \(\F_p^\times\). Define the two symmetric matrices
\[
 V_{ia}=\gamma^{ia},\qquad B_{ia}=\gamma^{-ia},\qquad 0\le i,a<s .
\]
Geometric summation gives \(VB=BV=sI\).
Each map has a linear circuit of size and construction time
\(\widetilde O(s)\) and depth \(O(\log(2s))\) on variable paths.
We detail the uniform construction, since the depth controls the cost
of recovering an integer digit.

For either sign, use the chirp reduction~\cite{blue} with
\(\xi=\gamma^{\pm1}\) and
\(\xi^{ia}=\xi^{\binom{i+a}{2}}\xi^{-\binom i2}\xi^{-\binom a2}\).
Scale the input, reverse it and convolve with the fixed kernel
\((\xi^{\binom j2})_{0\le j\le 2s-2}\). Read indices \(i+s-1\)
and scale the output. Short repeated squaring supplies all constants.
Indeed, if the reversed entry corresponding to \(a\) is at \(s-1-a\),
then the kernel index paired with it at output \(i+s-1\) is
\(i+a\), exactly as required. The circuit has only binary addition
and subtraction gates and multiplications by fixed field constants.

\step{Fixed-kernel convolution}
Use the polynomial ring method of fast multiplication
\cite{ck}. For length at most \(a\le256\) use direct sums. Otherwise
let \(b_0\) be the least power of two at least \(\sqrt a\) and
\(M_0=2b_0\). Split into blocks of \(b_0\) coefficients and pad the
block lists to \(M_0\). In
\(\F_p[Z]/(Z^{M_0}+1)\), use the \(M_0\)-point transform with
root \(\omega=Z^2\). It has \(\omega^{M_0/2}=-1\).
For \(0<j<M_0\) write \(j=2^e j'\) with \(j'\) odd. Translating
the index in the sum of the powers of \(\omega^j\) by
\(M_0/2^{e+1}\) negates the sum, hence it vanishes.
This gives inversion with the inverse root and factor \(M_0^{-1}\).

The even and odd halves use \(\omega^2\), with the same property
at half the length. Combine as \(E_i\pm\omega^i O_i\).
Root multiplication is a signed permutation of short coefficients,
so a transform costs \(O(M_0^2\log M_0)\) gates at depth \(O(\log M_0)\).
Prepare the fixed side in advance. At each point recursively compute a
length-\(M_0\) ordinary product with one side fixed, then fold by
\(Z^{M_0}=-1\). Invert the block transform. Neither block indices
nor products inside the original blocks wrap, since both degrees are
at most \(2b_0-2\). Overlap-add the blocks at spacing \(b_0\).
Each final coefficient gets contributions from at most two blocks.
In the recursive calls the entire transform of the fixed input is
available before the variable input arrives. Hence the pointwise
products require only linear circuits on the variable paths.

\newpage
\markright{Separating the requests}
With gate count \(S_0\) including preprocessing and variable depth \(D_0\),
\[
 S_0(a)\le M_0 S_0(M_0)+O(M_0^2\log M_0),\qquad
 D_0(a)\le D_0(M_0)+O(\log M_0).
\]
Since \(M_0<4\sqrt a\le a^{3/4}\), normalizing size by \(a\) costs at
most a factor 16 per level for \(O(\log\log a)\) levels. Depth is a
geometric sum in \(\log a\). This proves the circuit bounds, including
construction up to short arithmetic costs. No large smooth divisor of
\(p-1\) is required.

\subsection{Packing the row identities}
Lift the circuit for \(B\) by replacing constants with integer
representatives in \([0,p)\) and retaining additions and subtractions.
Execute without reductions. If its depth is \(D_0\), every row of the
resulting matrix \(\widehat B\) has absolute sum at most
\(R_*=(2p)^{D_0}\), by induction on gates. Thus \(\log R_*=O(\log^2 J)\).
The lift agrees with \(B\) modulo \(p\) but can lose symmetry.
For \(0\le t<s\), the two polynomial families
\[
 A_i(T)=\sum_{a<s}\widehat B_{ia}T^a,\qquad
 D_i(T)=\sum_{a<s}\widehat B_{ai}T^a
\]
both evaluate at \(\gamma^t\) to \(s\one_{i=t}\) modulo \(p\).
For the first family this is the \((i,t)\) entry of \(BV\).
For the second it is the \((t,i)\) entry of \(VB\).
This separation is the reason for using two transforms. It will
suppress all terms in the packed product except those whose two
row indices both equal \(t\).

Take a nonempty band from Lemma~\ref{packing} and \(p>r_0\).
Pad the rows to \(s\). Put \(C_* = s q J^2 R_*^2\).
Let \(P=2^\lambda\) be the first power of two above \(4C_*+2\)
and \(T_*=P^\Delta\). Generate \(P^e\) up to
\(e=(2s-1)\Delta-1\) by doubling. For each \(v<\Delta\) pass
\((P^{a\Delta+v})_{a<s}\) through the lifted circuit. This produces
\(P^v A_i(T_*)\) for every row. Accumulate
\[
 W_j=\sum_{(i',j,v)}P^v A_{i'}(T_*),\qquad
 V_\sigma'=\sum_{(\sigma,j)}W_j,\qquad
 U_i'=\sum_{(i,\sigma)} V_\sigma' .
\]
The sums use the same lists as before. Apply the lift to \(U'\).
A descending pass on the result, with \(\lambda\Delta\) doublings
per step, forms
\[
 Z_*=\sum_{a<s}T_*^a(\widehat B U')_a
     =\sum_{v<\Delta}P^v F_v(T_*),\qquad
 F_v(T)=\sum_{(i,\sigma),(\sigma,j),(i',j,v)}D_i(T) A_{i'}(T).
\]
To see the column orientation, expand the last pass alone.
\[
 \sum_{a<s}T_*^a\sum_{i<s}\widehat B_{ai}U_i'
     =\sum_{i<s}D_i(T_*)U_i'.
\]
Execute the inner sums together by one circuit call, then use the descending pass. Short circuit scalars act by
doubling and addition. Each \(F_v\) has degree at most \(2s-2\) and
coefficient magnitudes at most \(C_*\), by expanding at most \(qm_0^2\)
triples with at most \(s\) products per coefficient.

\newpage
\markright{Recovery and total work}
\subsection{From packed coefficients to the answer}
In the expansion of \(Z_*\), a coefficient of \(T^a\) in \(F_v\)
occupies position \(a\Delta+v\). Once higher positions have been
removed, the absolute contribution below position \(e\) is bounded by
\[
 C_*\sum_{j<e}P^j < P^e/4 .
\]
For \(e=0\) the sum is zero. Recover the integer coefficient \(c_e\)
by binary search in \([-C_*,C_*]\). Compare twice the residual to
\((2h+1)P^e\) to decide whether \(c_e>h\). Subtract \(c_eP^e\)
and continue. The margin follows from \(C_* /(P-1)<1/4\). All trial scalars have \(O(\log^2 J)\) bits.
They act by charged additions, subtractions and doublings.
The decoded integers are ordinary binary strings.

Reduce those strings modulo \(p\). For each \(v\) fold powers by
\(T^s=1\) and apply the short field circuit for \(V\).
At \(\gamma^t\) only \(i=i'=t\) contributes. For each occupied
\((t,v)\) the slot selects a unique column \(j_0\). Empty slots evaluate
to zero and are ignored. For an occupied slot,
\[
 F_v(\gamma^t)\equiv s^2
   \#\big\{((t,\sigma),(\sigma,j_0))\text{ in the two lists}\big\}
    \pmod p .
\]
Divide by \(s^2\) in the short field. The cost per prime for this
band is \(\oo(1+m_0+s\Delta)\), since \(q<2r_0\Delta\le2s\Delta\).
This includes the \(\Delta\) initial
transforms, the second lift, every position of the register and all
\(\Delta\) final transforms.

\step{Uniform choice of primes}
Take \(l_0=1+\lceil\log_2(J^2+1)\rceil\) distinct odd primes above
\(r_0\). Their product exceeds the bound \(J^2\). Ordinary
Chinese remaindering determines every count uniquely. For a
current solution \(x\in[0,D)\) and new residue \(y\bmod p\),
add \(D((y-x)D^{-1}\bmod p)\) to \(x\), then replace \(D\) by \(Dp\).
Start at \(x=0,D=1\). Extended Euclid and ordinary arithmetic use
\(O(\log^2 J)\)-bit intermediate moduli. Put \(j=r_0+l_0+2\) and
\(a=8j\lceil\log_2(2j)\rceil\). Sieve up to \(2a\). Indeed,
\[
  2^a\le 4^a/(2a+1)\le \binom{2a}{a}\le(2a)^{\pi(2a)} .
\]
The central term is maximal among \(2a+1\) terms. For the upper
bound, count multiples of each prime power in the factorials. Each power contributes at most one to the
valuation. Since \(\log_2(2a)\le8\lceil\log_2(2j)\rceil\), at least
\(j\) primes occur. Each field size is \(\oo(r_0)\). Factor \(p-1\)
by trial division and test successive generators by exponentiation
at \((p-1)/l\) for each prime divisor \(l\) of \(p-1\).
Accept if none of those powers is one. A proper divisor of \(p-1\)
divides at least one of these exponents. Cyclicity of the
multiplicative group of a finite field guarantees success, and trying
all candidates costs \(\oo(p)\).

\begin{proof}[Proof of Theorem B]
Since \(r_0\Delta\le q\), the whole product takes
\(\oo(1+m_0+q)\) time after compression, summing over logarithmically
many bands and primes. Empty requests return immediately. Sorting by
the original ordinary names costs an additional
\(\oo(1+m_0+q)\poly(\BB)\) in our application. Substitution into the
\(w(4+d)+1\) calls of Section~\ref{cost} gives Theorem B.
\end{proof}

\newpage
\section*{Evidence and attribution}
\markright{Evidence and references}
\addcontentsline{toc}{section}{Evidence and attribution}
Theorem A uses only the prescribed-entry program from~\cite{P}.
The companion retains its dependency closure under Apache-2.0.
The integer interpretation, index reduction, controller and binary
interface are specific to this application. The file
\texttt{formal/MinPlus.lean} lists entry checks. See
\texttt{verification.md} in \texttt{min-plus-convolution/integer-registers/v1}
for build inputs, audits and scope. Theorem B is a separate paper
argument. In particular, no formal claim about Theorem A uses the
running time of Theorem B.

\step{Disclosure}
This is an AI research candidate. OpenAI models working through
Codex developed the arguments, prepared the manuscript and proof code
and performed checks. Model reviews can share blind spots.
No human proof review or peer review is claimed.
LamKappa is the release maintainer only.

\step{Reuse}
The original manuscript and its source are offered under
\href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}
to the extent the applicable rights are held.
The layout adapts \emph{Witness Exchanges for Steiner Forests with
Component or Facility Budgets}, version 1, maintained by LamKappa
under the same license. The source gives the attribution and changes.
Code and dependent materials are covered separately.

\begingroup
\small
\renewcommand{\refname}{References}
\phantomsection

\endgroup
\end{document}